\documentclass[11pt]{article}
\usepackage[margin=.9in]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\R}{\mathbb R}

\newcommand{\op}{\mathrm{op}}
\newcommand{\as}{\asymp}
\title{Discriminating Maxwell and Proca vacua with two\\commuting, noisy field-strength readings}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\
\small\href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\\\small \href{https://orcid.org/0009-0004-1291-515X}{ORCID: 0009-0004-1291-515X}}
\date{Public research manuscript, Revision 3}
\begin{document}
\maketitle
\begin{abstract}
We compare free Maxwell and Proca vacua in a fixed double cone using
two spacelike-separated smeared field strengths measured on the same vacuum.
The nominal longitudinal reading is null for Maxwell; the transverse
reading has positive vacuum variance in each model. The two outputs share
an unknown gain and admit independent support-constrained calibration errors
and positive-semidefinite additive Gaussian electronics noise. If the
longitudinal nominal noise variance is \(\lambda\), the dimensionless mass
is \(\mu\), and calibration and covariance errors are at most small constants
times \(\mu\) and \(\mu^2\), respectively, the minimax number of fresh vacua
for conditional errors at most \(1/4\) is of order
\(1+(\lambda/\mu^2)^2\) uniformly down to \(\lambda=0\).
The lower comparison matches the entire transverse law with physically
allowed gains. We also characterize near contact by the distance between
the actual normalized covariance sets. The claims are about a specified
joint Gaussian readout, not arbitrary vacuum measurements or binary
controlled-Weyl probes.
At the joint low-noise scale, a constrained Maxwell quadratic
form gives the strict calibration boundary: on one side a bounded
number of vacua suffices, and on the other the two full Gaussian
laws coincide for physically admissible errors. The mixed entry
and positivity of the electronics covariance enter this boundary.
Two calibrated upstream gains now give a sharp strict-side rule
at a fixed nonzero floor: common electronics noise cancels in the
setting contrast, but relative setting drift at order \(\mu^2\)
can restore exact indistinguishability.
\end{abstract}

\section{Physical experiment and statistical model}
The earlier single-profile study \cite{tao197}
concerns a different measurement model. Here one fresh vacuum supplies
one pair of real readings using two commuting field observables.
In coordinates \(x=X/R\), put \(\mu=mR\), \(s=\mu^2\),
and \(D=\{|x^0|+|\mathbf x|<1\}\). For \(\tau=0,s\) use the Maxwell
or Proca vacuum, respectively. The two subdiamonds have radius \(2/5\)
and spatial centers \(\mp\mathbf e_3/2\) at time zero. Their closures
fit inside \(D\); any cross pair has spatial distance minus time distance
at least \(1/5\).
Translate the smooth bump \(u(x)=\exp[-1/(1-16|x|^2)]\) for
Euclidean \(|x|<1/4\), zero elsewhere, to the two centers, calling
the translates \(u_L,u_T\). This support fits since \(\sqrt2/4<2/5\).
Use real antisymmetric test tensors
\[
 L^{0i}=b_L\partial_i u_L,\qquad
 T^{0i}=b_T[\nabla\times(u_T\mathbf e_3)]_i,\qquad L^{ij}=T^{ij}=0.
\]
Choose positive \(b_L,b_T\) so each \(H^8(\R^4)\) norm is \(1/2\);
the squared norm sums spatial and time multi-index derivatives of order
at most eight over the six independent components. Actual tests
\(f=L+e_L,\ h=T+e_T\) have real smooth errors of norm at most \(\delta\)
compactly supported in their respective subdiamonds. The physical test
is \(R^{-2}f(X/R)\) and similarly for \(h\). This scaling puts the
vacuum covariance in dimensionless coordinates with mass parameter
\(\sqrt{\tau}\).

With Fourier phase \(e^{i(\omega x^0-\mathbf k\cdot\mathbf x)}\), write
\(r=|\mathbf k|,\ \omega=(r^2+\tau)^{1/2},\
n=\mathbf k/r,\ P=I-nn^{\mathsf T}\).
Use \(E_{f,i}=\widehat f^{0i}\),
\(H_{f,i}=-\sum_j k_j\widehat f^{ji}\), and set
\(X_f=\omega P E_f+H_f,\ Y_f=n\cdot E_f\).
For \(F(f)=\frac12\int F_{\alpha\beta}f^{\alpha\beta}\),
integration by parts gives, up to a common phase, the conserved
current \((\mathbf k\cdot E_f,\omega E_f+H_f)\). The massive longitudinal
polarization-tensor term proportional to \(pp/\tau\) vanishes on
contraction with this current. Subtracting its temporal component
in the Minkowski pairing, using \(H_f\perp n\), gives
\begin{equation}\label{shell}
 W_\tau(f,h)=\int\left(\overline X_f\cdot X_h+
        \tau\overline Y_fY_h\right)d\nu_\tau,\quad
 d\nu_\tau=\frac{d^3k}{2(2\pi)^3\omega},\quad Q_\tau(f)=W_\tau(f,f).
\end{equation}
At zero mass the transverse sum gives the first term directly.
Before transverse decomposition the commutator is a derivative smearing
of the causal scalar commutator, which has causal support by finite
propagation. Thus the Weyl groups commute for every real choice of
their parameters, and the spectral measures of the two observables
commute. The joint vacuum characteristic function is
\(\exp[-Q_\tau(\alpha f+\beta h)/2]\). This is a single joint spectral
reading, with no second copy or conditioning.

The observed pair adds centered Gaussian noise independent of the vacuum
and shares one amplitude gain. Its centered covariance is
\begin{equation}\label{cov}
 C_\tau=z\begin{pmatrix}Q_\tau(f)&\operatorname{Re}W_\tau(f,h)\\
           \operatorname{Re}W_\tau(f,h)&Q_\tau(h)\end{pmatrix}+B,\quad
 z\in[a,b],\quad
 B=\operatorname{diag}(\lambda,1)+U\succeq0,\quad
 U=U^{\mathsf T},\ \|U\|_{\op}\le\varepsilon .
\end{equation}
Here \(0<a<b\) are fixed squared-gain bounds and \(0\le\lambda\le1\).
Each hypothesis may have different allowed nuisances, held fixed across
repetitions; draws are independent across repetitions. Let \(N_{1/4}\)
be the least number giving both worst conditional errors at most \(1/4\),
with \(+\infty\) if no such number exists.

\section{The uniform crossover}
\begin{theorem}\label{cross}
There exist positive \(c,c'\) such that for all sufficiently small
\(s>0\), all \(0\le\lambda\le1\), \(\delta\le c\sqrt{s}\) and
\(\varepsilon\le c's\),
\[
  N_{1/4}\as 1+(\lambda/s)^2 .
\]
The constants are uniform in these parameters. At
\(\lambda=\delta=\varepsilon=0\) a single pair gives zero error.
\end{theorem}

The nominal gradient has \(X_L=0\) and the nominal curl has \(Y_T=0\)
pointwise. Translation only multiplies the Fourier data by phases.
Consequently the nominal mixed covariance is exactly zero and
\[
 Q_\tau(L)=\tau A_\tau,\quad Q_\tau(T)=t_\tau,\quad
 A_\tau=b_L^2\int r^2|\widehat u|^2d\nu_\tau,\quad
 t_\tau=b_T^2\int\omega^2|\mathbf k\times\mathbf e_3|^2|\widehat u|^2d\nu_\tau .
\]
Here the Fourier transforms are evaluated on the relevant shell.
Both \(A=A_0\) and \(t=t_0\) are positive by \(\int u>0\).
Differentiation in \(\tau\) is dominated at low momentum by
\(O(1+r^{-1})\) against \(d^3k\), using \(r^2/\omega^3\le1/r\);
rapid Fourier decay controls high momentum. Therefore
\(A_s=A+O(s),\ t_s=t+O(s)\).

A spatial integration by parts with \((1-\Delta_{\mathbf x})^4\)
and Cauchy--Schwarz gives
\(\big|\widehat e(\omega,\mathbf k)\big|\le C(1+r^2)^{-4}\|e\|_{H^8}\).
Together with \(|H_e|\le r|\widehat e|\) and \(\omega\ge r\),
this yields constants \(K,J>0\) with
\(Q_\tau(e)\le K\delta^2\) and \(\int|Y_e|^2d\nu_\tau\le J\delta^2\)
for \(\tau=0,s\). Thus
\begin{equation}\label{bounds}
 Q_0(f)\le K\delta^2,\quad
 s(\sqrt{A_s}-\sqrt{J}\delta)_+^2\le Q_s(f)
 \le(\sqrt{s A_s}+\sqrt{K}\delta)^2,\qquad
 Q_\tau(h)=t+O(s+\delta).
\end{equation}
The first lower bound for Proca keeps only the longitudinal square.
For general errors the cross term is bounded by
\(\sqrt{K t_\tau}\delta+\tau\sqrt{A_\tau J}\delta+K\delta^2\)
by \eqref{shell}; no independence of the two coordinates is imposed.

\begin{proof}[Proof of Theorem~\ref{cross}]
The first observed variance has upper Maxwell bound
\(M=\lambda+\varepsilon+bK\delta^2\) and lower Proca bound
\(m=(\lambda-\varepsilon)_++aAs/2\).
For example, \(c=\sqrt{aA/(8bK)}\) and \(c'=aA/16\) give
\(m-M\ge aAs/4\) for sufficiently small \(s\). We used PSD to
truncate the lower electronics endpoint, including at zero.
Both variances are at most \(C(\lambda+s)\).
Threshold the empirical first-coordinate square at \((m+M)/2\).
Its variance is \(2V^2/N\) at true variance \(V\), also if \(V=0\).
Chebyshev proves the upper rate, without estimating gain.

For the lower bound choose both profile errors and \(U\) zero.
Take \(z_0=a\max(1,t_s/t)\), \(z_s=a\max(1,t/t_s)\), in \([a,b]\)
for all small \(s\). The full covariances are then exactly
\(\operatorname{diag}(\lambda,v)\) and
\(\operatorname{diag}(\lambda+d,v)\) with \(v=1+a\max(t,t_s)\)
and \(d=z_s s A_s\as s\). For \(\lambda>0\) the identical
second coordinate cancels from the Gaussian affinity, whose square is
\(2\sqrt{1+x}/(2+x)\) with \(x=d/\lambda\).
One minus this square is
\((\sqrt{1+x}-1)^2/(2+x)\le x^2/8\).
For \(N\) repetitions, total variation squared is bounded by one
minus the \(N\)th power of the squared affinity, hence by \(Nx^2/8\).
Two conditional errors at most \(1/4\) require total variation at
least \(1/2\). This proves \(N\gtrsim(\lambda/s)^2\).
At least one observation is needed even when \(\lambda=0\), where
no singular law is inverted. With all errors and \(\lambda\) zero,
test whether the first coordinate is exactly zero.
\end{proof}

\section{Distance near covariance contact}
Robust minimax testing of Gaussian covariance alternatives is a
well-established statistical problem; see, for example, Burnashev
\cite{burnashev}. The issue here is the particular physically attainable
two-component covariance sets, including the support, calibration,
gain and electronics constraints, rather than a general new Gaussian
testing principle.

For bounded \(\delta/\sqrt s\) and \(\varepsilon/s\), allow larger
constants than in Theorem~\ref{cross}. Let \(\mathcal C_\tau\) be
the closure of the physically attainable matrices in \eqref{cov}.
Put \(D_s=\operatorname{diag}(\lambda+s,1)\) and
\[
 H=\min_{C_0\in\mathcal C_0,C_s\in\mathcal C_s}
       \|D_s^{-1/2}(C_s-C_0)D_s^{-1/2}\|_{\op}.
\]
For small \(s>0\) these are bounded compact scaled sets and
\(N_{1/4}\as 1+H^{-2}\) if \(H>0\). At \(H=0\) the minimax
worst conditional error is \(1/2\) for every fixed finite number.

Indeed, \eqref{bounds} and PSD give a uniform scaled upper norm.
For Proca the longitudinal Gram contribution to the quadratic form
at \((x,y)\) is at least \(aAs x^2/4-bsJ\delta^2 y^2\), by
\(\|u+v\|^2\ge\|u\|^2/2-\|v\|^2\). The transverse Gram is PSD.
Electronics contribute at least
\([(\lambda-\varepsilon)_+-4\varepsilon^2]x^2+
(3/4-\varepsilon)y^2\) by the norm cap. Thus the total bounds
\(c_1[(\lambda+s)x^2+y^2]\) below for some \(c_1>0\):
use \(\lambda\le(\lambda-\varepsilon)_++\varepsilon\) and
\(\varepsilon=O(s)\). Scaled Proca covariances are uniformly positive.
For small \(H\), a closest pair has both matrices uniformly positive.
The Gaussian divergence is \(O(H^2)\) by the eigenvalue formula
\(\frac12\sum_j(\rho_j-1-\log\rho_j)\) for relative covariance
eigenvalues, followed by a quadratic bound near one. Approximation
from the actual sets is legitimate in total variation for each fixed
\(s>0\) at these positive-definite matrices. This gives the lower rate
and indistinguishability at contact. Away from small \(H\), one draw
is a sufficient order lower bound. For the upper bound, compare the
empirical scaled covariance with the two closed sets and choose a nearest
one. Gaussian fourth moments and the scaled norm cap give mean squared
Frobenius error \(O(1/N)\); an operator norm error less than \(H/2\)
suffices. This argument also permits a singular Maxwell law.

The scale is not whitening by the actual covariance; \(D_s\) is
invertible for \(s>0\), even at \(\lambda=0\).
Ignoring off-diagonal entries can only lower the distance: changes
to those entries depend on the same calibration errors as the diagonal
variances. In the joint experiment one cannot vary the diagonals as if
they arose from independent vacuum copies and then assume the mixed
entry can always be cancelled by electronics. We claim no identity
between a diagonal distance and the joint distance.
\section{An exact strict-side calibration boundary near zero noise}
\label{sec:contact}
The distance in Section 3 is a criterion in terms of the two
physical covariance sets. We now evaluate which strict side of
contact the sets occupy in the joint low-noise scaling, without
replacing their mixed entry by an independent nuisance. The
zero-mass field limit itself is a different question; compare
Schambach and Sanders \cite{schambach}.
The result here concerns only the fixed test supports and noisy
joint Gaussian experiment of Section 1.

Put \(\lambda=\ell s\), \(\delta=D\sqrt s\), and
\(\varepsilon=Es\), with fixed \(\ell,D\ge0\), \(E>0\), and
leave both gain ranges equal to the original \([a,b]\). Let
\(\mathcal H_L\) be the real \(H^8\)-closure of smooth compactly
supported two-forms in the longitudinal subdiamond, and write
\(B_L\) for its unit ball. With \(A=A_0>0\) as above, define
\[
 \begin{split}
  \Lambda(g)&=\operatorname{Re}W_0(g,T),\\
  K_*&=\max_{\substack{g_0,g_1\in B_L\\
                       \Lambda(g_0)=\Lambda(g_1)}}
            \bigl[Q_0(g_0)-Q_0(g_1)\bigr],\\
  C_{\rm el}&=E+\min(E,\ell).
 \end{split}
\]
The constraint in \(K_*\) uses the actual transverse reference
and actual Maxwell quadratic form. It is not a free parameter
fit to a covariance matrix.

\textbf{Theorem 2.}
\(K_*>0\) and the maximum exists. For all sufficiently small \(s>0\):
\begin{itemize}
 \item If \(a(A-D^2K_*)>C_{\rm el}\), the two covariance sets in
 Section 3 have scaled operator-norm distance bounded below
 by a positive constant, independent of \(s\). In particular
 \(N_{1/4}=\Theta(1)\) in this scaling.
 \item If \(a(A-D^2K_*)<C_{\rm el}\), two physically admissible
 choices with smooth tests have \emph{identical} whole
 covariance matrices. There is then no test with both
 conditional errors below \(1/2\), for any number of
 repetitions.
\end{itemize}
No claim is made at equality or at \(E=0\). The ceiling at
\(\min(E,\ell)\) comes from positive semidefiniteness of the
electronics covariance, not from allowing a negative variance.
When \(aA>C_{\rm el}\), the two strict sides give the calibration
threshold \(D^2=(A-C_{\rm el}/a)/K_*\). Constants in the positive
distance may depend on the fixed strict margin.

\subsection{Compactness and the mixed-entry constraint}
On either fixed subdiamond the shell evaluations of a unit \(H^8\)
test obey \(|\widehat g(\omega,k)|\lesssim(1+r^2)^{-4}\).
The same bound holds for \(\partial_\omega\widehat g\):
multiply \(g\) by the bounded time coordinate on the support
before performing the same spatial integrations by parts.
On the positive shell the transverse integrand in (1), with
the \(1/\omega\) included, splits into terms with factors
\(\omega\), \(1\), and \(r^2/\omega\) multiplying bounded
angular combinations of these Fourier transforms. Their
\(s\)-derivatives are bounded by an integrable radial majorant
times the two \(H^8\) norms: \(\partial_s\omega=1/(2\omega)\),
\(r^2/\omega^3\le1/r\), and derivatives of shell evaluations
also cost at most \(1/(2r)\). The longitudinal factor \(s/\omega\)
and its derivative have the same integrable type at zero
(\(s/\omega^3\le1/r\)); rapid Fourier decay handles infinity.
Thus \(W_s-W_0=O(s)\) on bounded test balls, including for mixed
arguments in the two subdiamonds. The shell map at zero mass
is compact from each such \(H^8\) ball into the Hilbert
space defining \(Q_0\). Indeed Rellich gives subsequential
strong \(L^2\) convergence on a bounded box containing the
support, hence pointwise Fourier convergence by Cauchy--Schwarz
on that box. The same bound on the shell gives strong
convergence by dominated convergence. This proves weak-ball
continuity of \(Q_0,\Lambda\) and attainment of \(K_*\).

For strict positivity, take a smooth radial bump \(w\) in the
longitudinal subdiamond and a pure electric test
\(g^{0i}\) proportional to \([\nabla\times(w e_1)]_i\),
with all spatial-spatial entries zero. Rotation by \(\pi\)
around the common longitudinal center axis takes \(g\) to
\(-g\) and fixes the nominal \(T\); the supports are invariant.
Vacuum rotational invariance gives \(\Lambda(g)=0\).
Choose a nonnegative nonzero bump so its transform is nonzero
near zero. The shell transverse curl is nonzero on an open
set, hence \(Q_0(g)>0\). Normalize \(g\) to unit \(H^8\) and
pair it with zero. In constructions below one can approximate
any admissible maximizing pair by smooth admissible pairs
without losing the equality of \(\Lambda\). Shrink both
toward zero to create norm slack, approximate in \(H^8\),
and if \(\Lambda\ne0\) correct their small difference using
one fixed smooth test on which \(\Lambda\ne0\).
If \(\Lambda=0\), no correction is needed.

For an allowed gain \(z_\nu\) and profile errors
\(D\sqrt s\,g_\nu,D\sqrt s\,k_\nu\) in the two subdiamonds,
let \(\nu=0,1\) denote mass parameters \(0,s\). The entries
of the signal covariance \(S_\nu\) before gain and
electronics have uniformly the expansions
\[
 \begin{split}
  (S_\nu)_{11}&=s\{\nu A+D^2Q_0(g_\nu)\}+o(s),\\
  (S_\nu)_{12}&=D\sqrt{s}\,\Lambda(g_\nu)+O(s),\\
  (S_\nu)_{22}&=t+O(\sqrt{s}),\qquad t=t_0>0.
 \end{split}
\]
For the first line use \(X_L=0\), so the nominal square is
\(\nu s A_{\nu s}\) and its mixed calibration term is
\(O(s^{3/2})\), not \(O(s)\).
For the second line use \(Y_T=0\) and \(W_{\nu s}(L,T)=0\),
and retain the error-error contribution at order \(s\).
These estimates use the same local perturbations for all
three entries.

\subsection{Outside: no asymptotically coincident normalized pair}
If the scaled distance has a subsequence tending to zero,
choose approximately minimizing physical pairs (closure causes
no difficulty). Their \(22\) differences tend to zero, hence
along a subsequence both gains tend to the same \(z\in[a,b]\),
because \(t>0\).
The \(12\) difference is \(o(\sqrt{s})\), so when \(D>0\)
the weak limits of the longitudinal errors satisfy
\(\Lambda(g_0)=\Lambda(g_1)\). Compactness above passes
\(Q_0\) to the limit. When \(D=0\) this constraint is moot.
The \(11\) difference is \(o(s)\).
Each scaled electronic correction to that entry belongs to
\([-\min(E,\ell),E]\), using both the operator norm and PSD.
The limit of the Proca-minus-Maxwell signal difference in
that entry, divided by \(s\), is
\(z[A-D^2(Q_0(g_0)-Q_0(g_1))]\).
Outside the proposed boundary this is at least
\(a(A-D^2K_*)>C_{\rm el}\) (in particular the bracket is
strictly positive). The electronics cannot cancel it.
This contradiction establishes the stated positive scaled
distance. Applying Section 3, or the empirical scaled covariance
upper bound directly, proves the uniform trial count.

\subsection{Inside: an exact physical common covariance}
Choose a gain \(z\) strictly inside \([a,b]\), sufficiently near
\(a\), then pick smooth admissible paired directions with
\(\Lambda(g_0)=\Lambda(g_1)\) and
\(J=Q_0(g_0)-Q_0(g_1)\) near \(K_*\). Use the same scale
factor in \([0,1]\) on both directions if necessary.
The scalar \(z(A-D^2J)\) can be placed strictly inside
\((-C_{\rm el},C_{\rm el})\): at zero directions it is
\(zA>0\), and moving continuously toward the near-maximizer
nets a value strictly below \(C_{\rm el}\); for \(D=0\)
the strict hypothesis already gives the result at zero.
Keep the transverse test exactly \(T\) under both hypotheses.
Take \(z_0=z\) and \(z_1=z t/t_s=z+O(s)\), still allowed.
The transverse \emph{signal} variances now match exactly.
In the mixed entry the nominal terms vanish and
\[
 z_1D\sqrt s\,\operatorname{Re}W_s(g_1,T)
       -z_0D\sqrt s\,\operatorname{Re}W_0(g_0,T)
       =O(s^{3/2})
\]
because the leading functionals match and the transverse
profiles were not perturbed. The \(11\) signal mismatch \(sd_s\)
has \(d_s\to z(A-D^2J)\).

Choose real \(u_0,u_1\) strictly inside
\((-\min(E,\ell),E)\) with \(u_0-u_1=\lim d_s\).
Make an \(o(1)\) adjustment so their difference equals \(d_s\)
exactly. Start the two electronics corrections at
\(\operatorname{diag}(su_\nu,0)\).
Assign the \(O(s^{3/2})\) mixed signal mismatch to opposite
electronic mixed entries (or to just one of them), so the
two observed mixed entries coincide exactly. The perturbation
norm remains at most \(Es\) by the strict initial norm slack.
The electronic matrices themselves remain positive:
their \(11\) entries are positive constants times \(s\), their
\(22\) entries are 1, and the square of the added mixed entry
is \(O(s^3)\). This is valid even at \(\ell=0\),
without invoking an unphysical negative electronic variance.
All mean vectors are zero. The two full Gaussian laws are
therefore identical at every sufficiently small positive \(s\),
not just identical to leading order. No local quantum
measurement outside this stipulated joint readout is addressed.

\section{Two upstream gains separate a common detector floor}
The previous sections use a single gain setting. A poorly known
electronics covariance can then be statistically indistinguishable
from a physical signal covariance. We now ask whether a second setting
removes that ambiguity without eliminating the electronics noise.

Keep exactly the two field-strength profiles, their support and error
balls, and the unknown gain \(z\in[a,b]\). Set \(\delta=D\sqrt{s}\).
Denote the resulting vacuum \(2\times2\) covariance by \(V_\tau\) and
write \(S_\tau=zV_\tau\). In independent fresh-vacuum trials the
experimenter chooses one of two known, fixed variance multipliers
\(0<\alpha_-<\alpha_+\) acting upstream of the additive electronics
noise. At setting \(j\) the centered Gaussian covariance is
\[
 C_{\tau,j}=\alpha_j S_\tau+B+E_j .
\]
Here \(B\) ranges over a fixed compact class of real symmetric matrices
with nonempty interior and eigenvalues bounded above and away from
zero. The same \(B,z,f,h\) apply in both settings, but are allowed to
differ between hypotheses. Symmetric \(E_j\) are fixed setting-specific
errors with \(\|E_j\|_{\op}\le \rho s\), \(\rho\ge0\); they need not be
shared between hypotheses. At small \(s\) the floor ensures positive
electronics covariance. Write \(\Delta_\alpha=\alpha_+-\alpha_-\).
The assumption that the bulk of the noise is downstream of the
controlled gains is part of the experiment specification, not a
consequence of using two gains.

\begin{theorem}
With \(A,K_*\) from Section 4, the two physical signal covariance
sets satisfy
\[
 \lim_{s\downarrow0}\frac{1}{s}
   \inf\|S_0-S_s\|_{\op}=a(A-D^2K_*)_+ .
\]
If \(\Delta_\alpha a(A-D^2K_*)>4\rho\), then the deterministic
hard-budget number of fresh vacua for worst conditional error at
most \(1/4\) is \(\Theta(s^{-2})\), even allowing data-dependent
setting choices. If \(\Delta_\alpha a(A-D^2K_*)<4\rho\), there
are physically admissible pairs yielding identical complete
Gaussian laws at both settings for every sufficiently small \(s>0\).
This includes \(D^2K_*>A\) with \(\rho=0\).
No conclusion is asserted on the equality line.
\end{theorem}

\paragraph{Lower bound on the signal distance.}
The nominal profiles and the same gain already give distance \(O(s)\).
Consider pairs with distance \(O(s)\) and pass to a subsequence
on which both gains converge. The transverse entry
\(zt+O(\sqrt{s})\) forces their common limit \(z_*\).
For \(D>0\), write the longitudinal errors as \(D\sqrt{s}\,g_i\)
with \(g_i\in B_L\). A subsequence converges weakly in \(H^8\);
the shell bounds and compactness of Section 4 give convergence of
\(Q_0\) and \(\Lambda\), including when evaluated first at the moving
positive shell. The mixed entries equal
\(zD\sqrt{s}\,\Lambda(g_i)+O(s)\) uniformly, so the two limiting
\(\Lambda\)'s agree. After scaling by \(s\), the Proca minus Maxwell
longitudinal difference has lower limit at least
\(z_*(A-D^2K_*)\), by the longitudinal expansion of Section 4.
For \(D=0\) it is \(z_*A\) directly. A diagonal entry is bounded in
absolute value by the operator norm. Taking a near-minimizing sequence
gives the claimed nonnegative lower bound, including the case
\(A-D^2K_*\le0\).

\paragraph{The exact mixed constraint has a physical correction direction.}
For this particular \(T\), \(\Lambda\) is not identically zero on
smooth longitudinal-subdiamond tests. To verify this, take an
arbitrary electric test in the left subdiamond. In \eqref{shell}
at \(\tau=0\), the curl in \(T\) eliminates the longitudinal
projection. Its real cross kernel is, up to the nonzero normalization
\(b_T\) and an overall sign, the vector obtained by applying
\(\partial_t^2\nabla\times\) to \((u_T*D^+)(t,\mathbf x)\mathbf e_3\),
where in the spacelike region
\[
 D^+(t,\mathbf x)=\frac{1}{4\pi^2(|\mathbf x|^2-t^2)} .
\]
The convolution uses the spacetime difference; a time-reflected
representation gives the same real kernel there. The expression
follows from the \(r^2\) factor of the two electric fields and the
spatial derivative of \(u_T\); no causal commutator replaces the
symmetric covariance. Put the origin at the right center.
On the connected region \(|\mathbf x|>|t|+2/5\), the kernel is real
analytic, since the compact support is uniformly spacelike locally
and the rational integrand extends holomorphically near each point.
This region contains the left subdiamond. On
\(t=0,\ \mathbf x=R_0\mathbf e_1\) as \(R_0\to\infty\), the derivative
has a nonzero component of order \(R_0^{-5}\), with leading vector
proportional to \((\mathbf e_1\times\mathbf e_3)\int u_T\):
differentiate \(D^+\) twice in \(t\) and once in \(\mathbf x\), then
Taylor expand at the observation point with bounded integration
displacement. The next term is \(O(R_0^{-6})\). A component therefore
cannot vanish on the whole left subdiamond by real analytic
continuation. Testing it there against a smooth localized electric
component gives a real smooth \(w\) with \(\Lambda(w)\ne0\).

\paragraph{Matching the two remaining entries exactly.}
Choose smooth \(g_0,g_1\) strictly inside \(B_L\) with equal
\(\Lambda\) and \(K=Q_0(g_0)-Q_0(g_1)\) arbitrarily close to
\(K_*\). This follows by shrinking a maximizing pair, approximating
in \(H^8\), and repairing the equality with an arbitrarily small
multiple of \(w\). Scale the two errors by the same real
\(v\in[0,1]\). Set both transverse tests exactly to \(T\). With
any fixed interior \(z\), take \(z_0=z,\ z_s=zt_0/t_s\).
These are legal at small \(s\), and match the transverse entry
exactly. The nominal mixed entries vanish for both masses.
For \(D>0\), replace \(vg_1\) by \(vg_1+\xi_s(v)w\), where
\[
 \xi_s(v)=
 \frac{z\,v\Lambda(g_0)-z_s\,v\operatorname{Re}W_s(g_1,T)}
      {z_s\operatorname{Re}W_s(w,T)} .
\]
The denominator is bounded away from zero, and shell smoothness
gives \(\xi_s(v)=O(s)\) uniformly. This matches the true mixed
entry at each \(s\), retains the support and strict ball margin,
and gives the Proca minus Maxwell longitudinal slope difference
\[
 s z(A-D^2v^2 K)+o(s)
\]
uniformly in \(v\). If \(A<D^2K_*\), choose \(K>A/D^2\);
the signs at \(0,1\) differ, and a continuous root yields exact
full signal equality. If \(A\ge D^2K_*\), use \(v=1\) and let
\(K\) tend to \(K_*\) and the fixed interior \(z\) tend to \(a\)
after the small-\(s\) limit. For \(D=0\) the matching nominal
profiles require no repair. This proves the signal-distance
limit, including the zero limiting coefficient at equality
without claiming exact equality there.

\newpage
\paragraph{Distinguishability and a genuine two-setting alias.}
The setting contrast removes \(B\) exactly and is
\(\Delta_\alpha S_\tau+E_+-E_-\).
The difference between two hypotheses' nuisance contrasts has
norm at most \(4\rho s\). On the strict separated side the physical
contrast sets therefore have distance at least \(c s\).
Using a fixed equal split of trials, estimate each covariance by
the average of the uncentered outer products (the means are zero).
Uniformly bounded covariance gives bounded variances of all entries;
Chebyshev and a union bound give error probability at most \(1/4\)
for nearest-set testing with \(O(s^{-2})\) trials. The converse
takes nominal profiles, the same fixed interior \(B,z\), and zero
drifts. At both settings their covariances differ by \(O(s)\)
and have a common positive eigenvalue floor. The Gaussian
relative entropy is \(O(s^2)\) per setting by the quadratic
expansion of trace minus log determinant on a neighborhood of
the identity. The conditional chain rule for a data-dependent
sequence (padding any early stop to the hard budget) and
Pinsker's inequality give the matching \(\Omega(s^{-2})\).

For the strict overlap side with \(\rho>0\), choose a pair of
legal signal covariances with
\(\Delta_\alpha\|S_0-S_s\|_{\op}<4\rho s\), using the distance
limit; if the coefficient is negative before taking the positive
part, exact equality is already available. Put \(G=S_0-S_s\),
\(\bar\alpha=(\alpha_-+\alpha_+)/2\), and choose an interior
electronics matrix \(B_*\). Use
\[
 B_0=B_*-\bar\alpha G/2,\qquad B_s=B_*+\bar\alpha G/2,\qquad
 E_{0,j}=-(\alpha_j-\bar\alpha)G/2,\quad E_{s,j}=-E_{0,j}.
\]
Both base matrices are allowed for sufficiently small \(s\).
Each drift has norm \(\Delta_\alpha\|G\|_{\op}/4\);
the full covariances coincide exactly at both settings. When
\(\rho=0\) on the strict overlap side use the exact signal
equality above and common electronics. At one setting even
with \(D=0,\rho=0\), the interior \(B\) can absorb the nominal
\(O(s)\) covariance difference exactly. Thus the added setting
can change identifiability, not merely improve a prefactor.
The two-setting guarantee requires relative electronics calibration
on the variance scale \(s=(mR)^2\); it is not a hardware claim
or a result for arbitrary local measurements.

\section*{Declarations}
\paragraph{AI usage declaration.} The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.
\paragraph{Data and code availability.} No empirical datasets were used. The accompanying diagnostic scripts are included in the reproducibility archive; the claims in the paper are analytic.

\end{document}